\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=13pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,mathpazo}
\usepackage{microtype,xcolor,fancyhdr,booktabs,tikz}
\definecolor{ink}{HTML}{172F43}
\definecolor{sea}{HTML}{006864}
\definecolor{rust}{HTML}{9D4128}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Many long systoles in every sufficiently large genus},pdfauthor={Saijun Wang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\OO}{\mathcal O}
\newcommand{\FF}{\mathbb F}
\DeclareMathOperator{\nrd}{nrd}
\DeclareMathOperator{\trd}{trd}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\sys}{sys}
\DeclareMathOperator{\Kiss}{Kiss}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\arcosh}{arcosh}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{\vspace{-1.8em}\Large\bfseries\color{ink}Many long systoles in every sufficiently large genus}
\author{Saijun Wang}
\date{\small December 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
For every sufficiently large integer $g$, we construct a closed orientable
hyperbolic surface of genus $g$ with at least
$g^{4/3}\exp(c\log g/\log\log g)$ distinct unoriented shortest closed
geodesics, each of length at least
$(4/3)\log g+4c\log g/\log\log g$. Here $c$ is any fixed constant
between $0$ and $(\log 2)/135$. These surfaces disprove the uniform
versions of Schmutz Schaller's conjectures stated by Parlier, including
the kissing number bound in the remarks to K3 Problem 2.12(a). We allow independent scalar signs in
a congruence subgroup of a fixed arithmetic lattice and prescribe the
least absolute trace. We count geodesics of this trace by optimal
embeddings of real quadratic orders. To prescribe the genus, we combine
an approximation by sums of cubic values with two surface gluings.
\end{abstract}
\begin{center}
\end{center}

\section{Introduction}\label{sec:intro}

A \emph{systole} of a closed hyperbolic surface $X$ is a shortest
noncontractible closed geodesic. Write $\sys(X)$ for its length and
$\Kiss(X)$ for the number of systoles, counting each geometric curve
once, without orientation. All surfaces in the extremal problems below
are connected, closed and orientable, with curvature $-1$. For $g\ge2$
put
\[
  K(g)=\max_{\operatorname{genus}(X)=g}\Kiss(X),\qquad
  S(g)=\sup_{\operatorname{genus}(X)=g}\sys(X).
\]
The finiteness of $K(g)$ follows, for example, from Parlier's upper
bound \cite{Parlier}. Can both the length and the number of shortest
geodesics exceed the scales suggested by principal congruence surfaces?

Following Schmutz Schaller \cite{SS97,SS98}, Parlier
\cite[Conjectures 1.1 and 1.2]{Parlier} formulated the bounds
\begin{equation}\label{eq:conj}
 S(g)\le \tfrac43\log g+C_1,\qquad K(g)\le C_2 g^{4/3}
\end{equation}
with absolute constants $C_1,C_2$. The second bound also appears
in Remark (2) to Greene's Problem 2.12 in the K3 list \cite{K3}.
Our main result gives simultaneous counterexamples. All logarithms are
natural, and $G(g)=\log g/\log\log g$ for $g\ge3$.

\begin{theorem}\label{th:every}
For each fixed $0<c<(\log 2)/135$ and every sufficiently large integer
$g$, there is a closed orientable hyperbolic surface $Z_g$ of genus $g$
such that
\[
 \Kiss(Z_g)\ge g^{4/3}\exp\{cG(g)\},\qquad
 \sys(Z_g)\ge \tfrac43\log g+4cG(g).
\]
\end{theorem}

Thus $K(g)/g^{4/3}$ and $S(g)-\tfrac43\log g$ both tend to $+\infty$.
The conclusions leave open the weaker possibilities
$\log K(g)/\log g\to4/3$ and $S(g)/\log g\to4/3$. The determination
of $K(g)$ in Problem 2.12(a) remains open.

\newpage
\subsection{The arithmetic examples}
The following theorem already contradicts both bounds in \eqref{eq:conj}.
It also identifies the order of the secondary terms on a specific
sequence of surfaces.

\begin{theorem}\label{th:main}
There are closed arithmetic hyperbolic surfaces $X_r$ of genera
$g_r\to\infty$ for which, writing $G_r=G(g_r)$,
\begin{align*}
 \sys(X_r)&=\tfrac43\log g_r+
       \left(\tfrac{4\log 2}{27}+o(1)\right)G_r,\\
 \log\big(\Kiss(X_r)/g_r^{4/3}\big)&=
       \left(\tfrac{\log 2}{27}+o(1)\right)G_r .
\end{align*}
\end{theorem}

The arithmetic constructions of Buser and Sarnak \cite{BS} and Katz,
Schaps and Vishne \cite{KSV} give the leading length coefficient
$4/3$. Makisumi \cite[Theorem 1.6]{Mak} proved a corresponding
restriction for principal congruence subgroups. For the number of
systoles, we build on Schmutz's use of arithmetic groups and conjugacy
classes \cite{Sch96a,Sch96b,SS97}. In dimension three, D\'oria and
Murillo \cite[Section 4]{DM} used index-two extensions of principal
congruence groups to produce large kissing numbers.

Here a level $N$ has $r$ distinguished prime factors. Allowing an
independent choice of sign at each of them divides the index by $2^r$.
The difficulty is that every new sign pattern might introduce a shorter
geodesic. We choose the rest of the level so that the differences from trace $2$,
after division by $N^2$ and reduction modulo one, are sums of
\emph{positive} reciprocals of prime squares with total less than
$1/12$. We realize the least nonzero sum by a quadratic unit. Two choices
of the level suffice to ensure a useful lower bound for the quadratic
$L$-value entering the count.

Sections~\ref{sec:level}--\ref{sec:sequence} prove Theorem~\ref{th:main}.
The exact count in Section~\ref{sec:count} also gives bounds for normal
congruence covers of the same lattice in Appendix~\ref{sec:upper}.
Only Sections~\ref{sec:level}--\ref{sec:all} are needed for
Theorem~\ref{th:every}.

\subsection{From a sequence to every large genus}
Katz and Sabourau \cite{KS} used disk surgery to change the genus while
retaining a systolic lower bound. Cai \cite{Cai} obtained the lower bound $\log g-12\log\log g$ for all sufficiently large genera. The public project of Gargava, based
on work with Cai and Liu \cite{CGL}, combines arithmetic surfaces, a
decomposition involving prime cubes and gluing to establish
$\liminf S(g)/\log g\ge4/3$. We use this strategy with a different
approximation argument and an additional requirement. A large collection
of shortest geodesics must remain \emph{exactly equal} in length.

We reserve one arithmetic surface for this collection. The auxiliary
surfaces may undergo a change of metric, but the reserved surface
is only cut along a single systole. Section~\ref{sec:glue} proves the
two gluing results, Section~\ref{sec:approx} gives the approximation
lemma, and Section~\ref{sec:all} assembles the surface of genus $g$.
No computer calculation is needed for the proofs.

\section{Independent signs and the shortest trace}\label{sec:level}

\subsection{The lattice and the sign conditions}
Fix the quaternion algebra $B$ over $\Q$ ramified precisely at $3$
and $7$, and fix a maximal order $\OO$. Such a division algebra exists
by the classification of quaternion algebras \cite[Chapters 14 and 17]{Voight}.
It is split over $\R$. Under a fixed real splitting
$B\otimes_\Q\R\simeq M_2(\R)$ the reduced norm $\nrd$ and reduced trace
$\trd$ are determinant and trace. Put
\[
 \OO^1=\{x\in\OO:\nrd(x)=1\},\qquad
 \Gamma=\OO^1/\{\pm1\}\subset\PSL_2(\R).
\]
This is a cocompact lattice. Its quotient of the hyperbolic plane
$\HH^2$ has area $\pi(3-1)(7-1)/3=4\pi$
\cite[Proposition 38.1.3 and Theorem 39.1.2]{Voight}. Consequently
a torsion-free subgroup of index $m$ gives a surface of genus $m+1$
by Gauss--Bonnet. For a hyperbolic element with lift $x$, the
translation length is $2\arcosh(|\trd(x)|/2)$, as follows by
diagonalizing $x$ over $\R$. We use the standard correspondence
between primitive conjugacy classes and oriented closed geodesics
\cite{Buser}.

Let $p_1<\dots<p_r$ be the first $r\ge1$ primes greater than $11$
congruent to $1$ modulo $4$. Set
\[
 P=\prod_{i=1}^r p_i,\qquad P_i=P/p_i,\qquad p=p_r.
\]
We start with any integer $A>2$ satisfying
\begin{equation}\label{eq:base}
 (A,42P)=1,\qquad (AP_i)^2\equiv-4\pmod{p_i^2}\quad(1\le i\le r).
\end{equation}
Write $N=AP$ and $z=AP_r=N/p$. Consider
\[
 \widetilde H=
 \{x\in\OO^1:x\equiv 1\bmod A\OO,\quad
 x\equiv 1\text{ or }-1\bmod p_i\OO\ \text{for each } i\}.
\]
Its image $H$ in $\Gamma$ is normal because every allowed reduction
is scalar. Since $-1\notin\widetilde H$, each element of $H$ has a
unique lift in $\widetilde H$. The full inverse image of $H$ is
$\pm\widetilde H$. These two groups of lifts will have different uses.
For $n\ge1$ write $V(n)=\prod_{q\mid n}(1-q^{-2})$, over primes $q$.
We use $\ll$ and $\asymp$ for inequalities up to positive constant
factors, uniform in the level unless stated otherwise.
\begin{lemma}\label{lem:index}
The index $m=[\Gamma:H]$ is
\[
 m=\frac{N^3}{2^{r+1}}V(N)\asymp N^3/2^r ,
\]
where the constants are absolute.
\end{lemma}
\begin{proof}
The algebra $B$ splits at all primes dividing $N$. At each such
prime $q$ we identify $\OO\otimes\Z_q$ with $M_2(\Z_q)$.
The reduction theorem for norm-one units of an indefinite Eichler
order over $\Q$ (including a maximal order)
\cite[Theorem 28.2.11(c)]{Voight} gives the surjection
\[
 \OO^1\longrightarrow \SL_2(\Z/A\Z)
                 \times\prod_{i=1}^r\PSL_2(\FF_{p_i})
\]
with kernel $\widetilde H$. Indeed, the prescribed components can be
lifted to local norm-one units, with integrality imposed at every other
finite place. At a split place reduction from $\SL_2(\Z_q)$ onto
$\SL_2(\Z/q^e\Z)$ is onto by elementary row operations. Counting
primitive first columns and then the $A$ choices of second column gives
$|\SL_2(\Z/A\Z)|=A^3\prod_{q\mid A}(1-q^{-2})$. Each projective factor
has order $p_i^3(1-p_i^{-2})/2$. Passing to $\Gamma$ divides the index
by two. The product $V(N)$ is bounded below by $1/\zeta(2)$.
\end{proof}

\begin{lemma}\label{lem:trace}
Every $x\in\widetilde H\setminus\{1\}$ satisfies
$|\trd(x)|\ge 2+z^2$. In particular $H$ is torsion-free.
\end{lemma}
\begin{proof}
For $t=\trd(x)$ one has $\nrd(x-1)=2-t$ and $\nrd(x+1)=2+t$.
Let $J$ consist of the indices at which $x$ reduces to $-1$.
Then $t-2$ is divisible by $A^2$ and by $p_i^2$ for $i\notin J$,
and $t+2$ is divisible by $p_i^2$ for $i\in J$. By \eqref{eq:base},
\[
 t=2+N^2(k+s_J),\qquad
 s_J=\sum_{i\in J}\frac{1}{p_i^2},\qquad k\in\Z .
\]
In fact each summand $N^2/p_i^2$ reduces to $-4$ modulo $p_i^2$
and to zero modulo all other required squares.
Now $0\le s_J<1/12$ by comparison with
$\sum_{n\ge13}n^{-2}<\int_{12}^{\infty}v^{-2}\,dv$.
If $k\ne0$, then $|t|\ge 11N^2/12-2>2+N^2/p^2$.
For $k=0$ and $J\ne\varnothing$, $s_J\ge p^{-2}$.
Finally, $t=2$ implies $x=1$ because $B$ is a division algebra.
\end{proof}

\subsection{Realizing the trace bound}
Choose $a\in\{1,2\}$ and impose two more congruences
\begin{equation}\label{eq:crt}
 z\equiv1\pmod{21},\qquad z\equiv a\pmod{11}.
\end{equation}
To see that such levels exist, choose a square root of $-1$ modulo
each $p_i$. It lifts to a root $u_i$ modulo $p_i^2$ because
the derivative of $X^2+1$ is nonzero at the root modulo $p_i$.
Requiring $AP_i\equiv 2u_i\bmod p_i^2$ fixes $A$ modulo $p_i^2$. Requiring $A$ odd and
imposing \eqref{eq:crt} now gives one residue class modulo $462P^2$
by the Chinese remainder theorem. In particular one may take
$P^2\le A<463P^2$. We will also use larger representatives.

For such a choice $A=A_a$ write
\[
 D=D_a=\frac{z^2+4}{p^2},\qquad
 K=\Q(\sqrt D),\qquad S=\Z[(1+\sqrt D)/2].
\]
Condition \eqref{eq:base} at $p$ makes $D$ integral. It is $5\bmod 8$ since $z,p$ are odd. Its reductions
at $3$ and $7$ are nonsquare units since $z^2+4\equiv5\bmod 21$.
Thus $S$ is a real quadratic order of discriminant $D$, locally
maximal at both ramified primes of $B$. Write $h(D)=|\Pic S|$ for
the ordinary invertible ideal class number.

\begin{lemma}\label{lem:embed}
There are exactly $4h(D)$ optimal embeddings $\iota:S\hookrightarrow\OO$
up to conjugation by $\OO^\times$. Here optimal means
$\iota(K)\cap\OO=\iota(S)$ for the induced field embedding.
\end{lemma}
\begin{proof}
Both $3$ and $7$ are inert in $K$, so the quaternion embedding criterion
gives $K\hookrightarrow B$ \cite[Proposition 14.6.7]{Voight}. The right ideal class
set of $\OO$ has one element by \cite[Theorem 28.2.11]{Voight}.
By \cite[Corollary 30.4.17 and Proposition 30.5.3]{Voight} the required
embedding number is $h(D)$ times a product of local embedding numbers.
Each factor at a place where $B$ splits is one, even where $S$ is nonmaximal. At $3,7$ the
local order is the ring of integers of the unramified
quadratic field, so each local factor is two.
\end{proof}

\begin{proposition}\label{prop:count}
Under \eqref{eq:base} and \eqref{eq:crt}, the surface
$X(A)=H\backslash\HH^2$ is closed and orientable, with
\begin{equation}\label{eq:size}
 \operatorname{genus}(X(A))-1=m=\frac{N^3V(N)}{2^{r+1}},\qquad
 \sys(X(A))=2\arcosh(1+z^2/2).
\end{equation}
\end{proposition}
\begin{proof}
The surface and genus assertions follow from Lemmas~\ref{lem:index}
and \ref{lem:trace}. In $S$ the elements
\[
 y=\frac{z+p\sqrt D}{2},\qquad u=y^2=1+zy
\]
satisfy $\operatorname{Norm}_{K/\Q}(y)=-1$ and
$\operatorname{Tr}_{K/\Q}(u)=2+z^2$. Indeed $z$ and $p$ are odd and
$y^2-zy-1=0$. For an embedding $\iota$ from Lemma~\ref{lem:embed},
the element $x=\iota(u)$ lies in $\OO^1$ and equals $1$ modulo
$z\OO$. Since $2y\equiv z\bmod pS$, we have
$2u\equiv 2+z^2\equiv-2\bmod pS$. Thus $x\in\widetilde H$ with the
single negative sign at $p$. Lemma~\ref{lem:trace} gives equality
in the length bound. We also obtain a unit $\iota(y)\in\OO^\times$
of reduced norm $-1$, a fact used below for the fixed order $\OO$.
\end{proof}

\paragraph{A small instance of the congruences.}
For $r=2$ take $p_1=13$, $p_2=17$. The four possible residues of
$(t-2)/N^2$ modulo one are
$0$, $1/169$, $1/289$ and $1/169+1/289$. The following two levels
illustrate how the residue at $11$ changes the quadratic character.
\[
\begin{array}{crrrr}\toprule
a&A&z=13A&D=(z^2+4)/289&D\bmod11\\ \midrule
1&2\,189\,347&28\,461\,511&2\,802\,967\,503\,125&9\\
2&838\,795&10\,904\,335&411\,434\,331\,461&10\\\bottomrule
\end{array}
\]
The asymptotic argument does not require a class number calculation
for either example.

\section{Counting the geodesics of least trace}\label{sec:count}

We give the count for any torsion-free subgroup $H$ obtained by
prescribing a subgroup $J$ of scalar signs modulo an integer $N>1$
coprime to $42$. Precisely, the full inverse image of $H$ in $\OO^1$
is the inverse image of $J$ under reduction modulo $N$, and
$-1\in J$. At each prime power dividing $N$, each member of $J$ is
$1$ or $-1$. In particular $H$ is normal. The examples in
Section~\ref{sec:level} have this form with the sign at all prime powers
of $A$ taken simultaneously. Put $X=H\backslash\HH^2$ and
$m=[\Gamma:H]$.

\subsection{Quadratic orders and the class number convention}
Let $d$ be a positive nonsquare quadratic discriminant, $S_d$ the
order of discriminant $d$ and $h(d)=|\Pic S_d|$ its ordinary class
number. Let $R(d)$ be the logarithm of the least unit greater than
one in a chosen real embedding. We use the unit theorem and the
description of orders in a quadratic field as
$\Z+c\OO_K$ for positive integers $c$, where $\OO_K$ is the ring of integers of the quadratic field $K$ \cite[Chapters I and II]{Neu}.
Write $\chi_d(n)=(d/n)$ for the Kronecker character, allowing an
imprimitive character. We will use
\begin{equation}\label{eq:class}
 2h(d)R(d)=\sqrt d\,L(1,\chi_d).
\end{equation}
For clarity, apply the analytic class number formula of Jordan and
Poonen \cite[Theorem 1.1]{JP} to $\operatorname{Spec}S_d$. Its zeta
function is $\zeta(s)L(s,\chi_d)$. Indeed a monic quadratic defining
the order has two distinct roots, is irreducible, or has a double
root modulo a prime $q$ according as $\chi_d(q)$ is $1,-1$ or $0$.
At $2$ this follows by using $(1+\sqrt d)/2$ when $d$ is odd
and $\sqrt d/2$ when $d$ is even. The local factors count the closed
points, so a double root contributes just $(1-q^{-s})^{-1}$.
The residue at $1$ is $2^2h(d)R(d)/(2\sqrt d)$, since there are
two real places and two roots of unity. This proves \eqref{eq:class}
also for nonmaximal orders. In particular all these $L$-values are
positive.

\subsection{The order determined by the shortest trace}
Let $T$ be the least trace greater than two among lifts in the full
inverse image of $H$. Both global signs are allowed, so
$\ell=\sys(X)=2\arcosh(T/2)$. At each $q^e\parallel N$, a lift
$\gamma$ of trace $T$ reduces to some $\varepsilon=\pm1$ modulo
$q^e$. Taking the norm of $\gamma-\varepsilon$ gives
$q^{2e}\mid 2-\varepsilon T$. Consequently
\[
 N^2\mid T^2-4,\qquad \Delta=(T^2-4)/N^2>0 .
\]
Since $N$ is odd, the scalar of $\gamma$ is uniquely determined
by $2b\equiv T\bmod N$. In particular $b\bmod N$ belongs to $J$.
The element $(\gamma-b)/N$ lies in $\OO$ and has discriminant
$\Delta$. Here $T^2-4$ is strictly between $(T-1)^2$ and $T^2$
for the integer $T\ge3$, so it is nonsquare.

Put $K=\Q(\sqrt\Delta)$, $\alpha=(T+N\sqrt\Delta)/2$ and
$S=\Z[(\alpha-b)/N]$. This is the order of discriminant $\Delta$.
The existence of $\gamma$ above proves integrality of the generator
by comparison of characteristic polynomials. Assigning $\alpha$ to
$\gamma$ identifies trace-$T$ lifts with embeddings $S\hookrightarrow
\OO$. Indeed every such embedding takes $\alpha$ to a norm-one
element reducing to $b$, and $\alpha$ generates the field.
Write $\Delta=d_K f^2$ with $d_K$ the field discriminant. For a fixed
embedding of $S$, the inverse image of $\OO$ in $K$ is a unique
overorder $S_d$ with $d=d_K c^2$, $c\mid f$. The extended embedding
of that order is optimal. Conversely, restricting each such optimal
embedding to $S$ counts every trace-$T$ lift exactly once.

Let $e(d)$ denote the product of the two local optimal embedding
numbers at $3$ and $7$, taken modulo local units. The argument of
Lemma~\ref{lem:embed} gives $e(d)h(d)$ classes modulo $\OO^\times$
\cite[Corollary 30.4.17 and Proposition 30.5.3]{Voight}. At either
ramified prime the factor vanishes unless the local algebra of $K$
is a field and the order there is maximal. In that case the factor is
two for an unramified extension and one for a ramified extension.

\begin{proposition}\label{prop:exact}
For a torsion-free subgroup defined by scalar signs modulo $N$ as above, the number of unoriented systoles on $X=H\backslash\HH^2$ is
\begin{equation}\label{eq:exact}
 \Kiss(X)=\frac{m}{\ell}
       \sum_{c\mid f}e(d_K c^2)\sqrt{d_K c^2}\,L(1,\chi_{d_K c^2}).
\end{equation}
For the surfaces of Proposition~\ref{prop:count} we have
$\Delta=D$ and $e(d_K c^2)=4$ for every $c\mid f$.
\end{proposition}

\begin{proof}
Fix an optimal embedding of $S_d$ and its element $\gamma$ of trace $T$.
We count in three steps.

\smallskip\noindent
\emph{From all units to norm-one units.}
The norm map on $\OO^\times$ has image $\{\pm1\}$ by
Proposition~\ref{prop:count}. The centralizer in $B$ of the nonscalar
element $\gamma$ is the embedded quadratic field, by the
centralizer theorem \cite[Corollary 4.4.5]{Voight}. Optimality therefore
identifies the stabilizer of the embedding in $\OO^\times$ with
$S_d^\times$. Each orbit splits into
$j=[\{\pm1\}:\operatorname{Norm}(S_d^\times)]$ orbits under
$\OO^1$. Projectivizing identifies no further positive-trace
conjugacy classes, since a change of global sign would change the trace.

Write $\bar\gamma$ for the image in $\Gamma$ and
$C=C_\Gamma(\bar\gamma)$. The same sign argument identifies $C$
with the norm-one units of $S_d$ modulo $\{\pm1\}$. It is infinite
cyclic. If a fundamental unit has norm $-1$, then $j=1$ and the
positive generator of $C$ comes from its square, of translation length
$\tau=4R(d)$. If it has norm $1$, then $j=2$ and $\tau=2R(d)$.
Both cases give $j\tau=4R(d)$.

\smallskip\noindent
\emph{From the base group to the surface group.}
The element $\bar\gamma$ is primitive in $H$, since a proper root in
$H$ would translate a shorter distance. Hence
$C\cap H=\langle\bar\gamma\rangle$ and $[C:C\cap H]=\ell/\tau$.
Normality ensures that all $\Gamma$-conjugates lie in $H$. Their
number of $H$-conjugacy classes is
\[
 |H\backslash\Gamma/C|
 =[\Gamma:HC]=m/[C:C\cap H]=m\tau/\ell .
\]

\smallskip\noindent
\emph{Forgetting orientation.}
Inversion pairs these oriented classes without fixed points in the
total set. An orientation-preserving isometry reversing a geodesic
axis is a half-turn and cannot lie in the torsion-free group $H$.
For each $d$ inversion preserves the overorder discriminant since it
replaces $\gamma$ by $T-\gamma$. The contribution of $d$ is therefore
\[
 \frac12 e(d)h(d)j\frac{m\tau}{\ell}
 =\frac{m}{\ell}e(d)\sqrt d\,L(1,\chi_d)
\]
by \eqref{eq:class}. Summing proves \eqref{eq:exact}. For our examples
$T=2+z^2$ gives $\Delta=(z^2+4)/p^2=D$. Removing square factors
preserves the nonsquare unit condition at both $3$ and $7$.
\end{proof}

\begin{corollary}\label{cor:estimate}
In the general setting of this section,
\[
 \Kiss(X)\ll \frac{m}{\ell}\sqrt\Delta\log(2\Delta).
\]
For the examples of Proposition~\ref{prop:count} we also have
$\Kiss(X)\ge (4m/\ell)\sqrt D\,L(1,\chi_D)$.
\end{corollary}
\begin{proof}
The lower bound is the $c=f$ term of \eqref{eq:exact}. For the upper
bound, the period of $\chi_d$ is at most $\Delta$ and its sum over a
period is zero. Partial summation gives, uniformly for $d=d_K c^2$,
\[
 L(1,\chi_d)\le
    \sum_{\substack{n\le\Delta\\ (n,c)=1}}\frac1n+O(1).
\]
Writing $a=f/c$ and using $\sqrt d=(c/f)\sqrt\Delta$, we obtain
\[
 \sum_{c\mid f}\frac{c}{f}L(1,\chi_{d_K c^2})
 \le \sum_{a\mid f}\ \sum_{\substack{n\le\Delta\\ (n,f/a)=1}}
        \frac1{an}+O\left(\sum_{a\mid f}\frac1a\right)
   \ll \log(2\Delta).
\]
Indeed $v=an$ determines $a=(v,f)$, so each $v\le f\Delta$ occurs at
most once, and $f\le\sqrt\Delta$. Now use $e(d)\le4$.
\end{proof}

\subsection{An example where the centralizer index matters}
Take $r=1$, $p=13$ and $A=29$. The identity $29^2+4=5\cdot 13^2$
implies \eqref{eq:base} with $D=5$. This example does not satisfy \eqref{eq:crt}. Those two congruences
supply sufficient conditions for the construction and a choice between
two characters in Section~\ref{sec:sequence}. Here the local hypotheses
can be checked directly. Both $3$ and $7$ are inert
in $\Q(\sqrt5)$, so Lemma~\ref{lem:embed} and the proof of
Proposition~\ref{prop:count} apply.

Write $\varphi=(1+\sqrt5)/2$. The ring $\Z[\varphi]$ is norm
Euclidean. Rounding the two coordinates of any field element leaves
$a+b\varphi$ with $|a|,|b|\le1/2$ and
$|a^2+ab-b^2|\le3/4$. Thus $h(5)=1$. The unit $\varphi$ is fundamental,
since a unit $1<v<\varphi$ and its conjugate $v'$ would satisfy
$0<|v-v'|\le v+1/v<\sqrt5$, impossible in $\Z[\varphi]$. Now
\[
 y=(29+13\sqrt5)/2=\varphi^7,\qquad u=\varphi^{14},\qquad
 \ell=28\log\varphi .
\]
The base translation length is $4\log\varphi$, so the index
$[C:C\cap H]$ is seven. With $e(5)=4$ and $f=1$, formulas
\eqref{eq:size}, \eqref{eq:class} and \eqref{eq:exact} give
\[
 m=\frac{(13^3-13)(29^3-29)}{4}=13\,300\,560,\qquad
 \Kiss(X)=\frac{2m}{7}=3\,800\,160 .
\]
This calculation illustrates the count without assuming that the
quadratic unit used to attain the trace bound is fundamental.
\section{Two levels and the arithmetic sequence}\label{sec:sequence}

We need a lower bound for a quadratic $L$-value. The two choices in
\eqref{eq:crt} let us avoid any lower bound for a single prescribed
real character. We include the argument, using the Euler product and
partial summation for Dirichlet series as in \cite{Dav}.

\begin{lemma}\label{lem:two}
Suppose $d_1,d_2\le M$ are positive nonsquare discriminants with
$\chi_{d_1}\chi_{d_2}$ nonprincipal. For sufficiently large $M$,
\[
 \max_{i=1,2} L(1,\chi_{d_i})\gg (\log M)^{-4}.
\]
\end{lemma}
\begin{proof}
Write $T=\log M$, $\chi_i=\chi_{d_i}$ and $s=1+T^{-7}$.
For any nonprincipal character $\chi$ of modulus $b\le M^2$,
\[
 |L(v,\chi)|\ll T,\qquad |L'(v,\chi)|\ll T^2\quad (1\le v\le2).
\]
Indeed the sums through $b$ have these bounds by absolute values,
and summation by parts with character sums bounded by $b$ bounds
the respective tails by $O(1)$ and $O(1+\log b)$.
For $s>1$,
\[
 \zeta(s)L(s,\chi_1)L(s,\chi_2)L(s,\chi_1\chi_2)\ge1 .
\]
In the logarithm of this product the summand for $q^k$ is
$(1+\chi_1(q)^k)(1+\chi_2(q)^k)/(kq^{ks})\ge0$.
As $\zeta(s)\ll T^7$ and $L(s,\chi_1\chi_2)\ll T$, at least one
of the two positive values $L(s,\chi_i)$ is $\gg T^{-4}$.
The derivative bound gives
$|L(s,\chi_i)-L(1,\chi_i)|\ll T^{-5}$, as required.
\end{proof}

\begin{lemma}\label{lem:paired}
Suppose $A_1,A_2$ satisfy \eqref{eq:base} and \eqref{eq:crt}, for
$a=1,2$ respectively, with $A_1\asymp A_2$. For all sufficiently
large $r$, one of the two surfaces $X=X(A_a)$ has
\begin{equation}\label{eq:pair}
 \frac{mN}{p^2(\log N)^5}\ll \Kiss(X)\ll \frac{mN}{p^2},
 \qquad m=\operatorname{genus}(X)-1,\quad N=PA_a .
\end{equation}
The constants may depend on the comparison constants for $A_1,A_2$.
\end{lemma}
\begin{proof}
We have $p^2D_a\equiv a^2+4\bmod 11$. Since $5$ is a square and
$8$ a nonsquare modulo $11$, the product character takes value $-1$
at $11$. Apply Lemma~\ref{lem:two} with
$M=10(P\max(A_1,A_2))^2$, which exceeds both discriminants.
For the choice with larger $L$-value, $\log M\asymp\log N$ and
$L(1,\chi_D)\gg(\log N)^{-4}$. Also
\[
 \sqrt D=\frac{\sqrt{(N/p)^2+4}}{p}\asymp\frac{N}{p^2},\qquad
 \ell=4\log(N/p)+O(1)\asymp\log N.
\]
For the last comparison, $\log p=o(\log P)$ by the prime number
theorem in the fixed progression $1\bmod 4$ \cite{Dav}.
Both estimates in \eqref{eq:pair} now follow from
Corollary~\ref{cor:estimate}, using $\log(2D)\ll\log N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Choose $P^2\le A_a<463P^2$ as in Section~\ref{sec:level} and
let $X_r$ be the surface selected by Lemma~\ref{lem:paired}. Write
$g_r=\operatorname{genus}(X_r)$. By \eqref{eq:size} and \eqref{eq:pair},
\begin{align*}
 \log g_r&=3\log N-r\log2+O(1),\\
 \sys(X_r)-\tfrac43\log g_r&=\tfrac43 r\log2-4\log p+O(1),\\
 \log\big(\Kiss(X_r)/g_r^{4/3}\big)
 &=\tfrac13 r\log2-2\log p+O(\log\log N).
\end{align*}
The fixed-progression prime number theorem gives
$p\sim2r\log r$, and summing $\log p_i$ gives $\log P\sim r\log r$.
Since $\log N=3\log P+O(1)$, we obtain $\log g_r\sim9r\log r$
and $G_r\sim9r$. Both $\log p$ and $\log\log N$ are $o(r)$,
which gives the two asserted asymptotics.
\end{proof}

\section{Two ways to join surfaces}\label{sec:glue}

We give two gluing lemmas with different purposes. The first preserves
a prescribed lower bound on length and allows small changes of genus.
It uses the disk surgery of Katz and Sabourau \cite[proof of Theorem 3.1]{KS}, with the extra
requirement that each gluing join different original surfaces. The second
preserves exact lengths on one chosen piece. For an earlier gluing
of copies of a surface cut along a systole, see Akrout and Muetzel
\cite{AM}. We allow the two surfaces to be different and bound how
many systoles the operation can lose. We use standard facts from
hyperbolic geometry as in \cite{Buser}.

\subsection{Changing the genus by disk surgery}

\begin{lemma}\label{lem:disk}
There is an absolute constant $c>0$ with the following property for
all sufficiently large $L$. Let $X_1,\ldots,X_s$, $s\ge 2$, be closed
connected orientable hyperbolic surfaces of genera $h_i$ and systoles at
least $L$. For every integer
\[
 s-1\le D\le c\min_i(h_i-1)e^{-L/2}/L^2
\]
there is a closed orientable hyperbolic surface of genus
$1+\sum_i(h_i-1)+D$ with systole at least $L$.
\end{lemma}

\begin{proof}
Put
\[
 R=\operatorname{arcsinh}(L/(2\pi)),\qquad B=L/2+2R+2 .
\]
A maximal $B$-separated subset of $X_i$ has at least
$2(h_i-1)/(\cosh B-1)$ members. Indeed its $B$-balls cover the surface
and each has area at most $2\pi(\cosh B-1)$, even beyond the injectivity
radius. As $e^B=O(e^{L/2}L^2)$, we may take $c$ small enough that
each such set has at least $D$ members.
Use a graph with one vertex for each $X_i$. Take a path through
all $s$ vertices and add $D-s+1$ edges parallel
to its first edge. At vertex $i$ choose as many centers as its degree.
In the universal cover of the original closed surface, distinct lifts
of the chosen centers are at least $B$ apart, since lifts of the same
center are at least $L$ apart and $B<L$ for large $L$.
Delete the open disks of radius $R$ about the chosen points. These
disks are embedded with disjoint closures and each boundary has length
$L$. Pair the circles by the edges of the graph, gluing by orientation-reversing
isometries of the induced boundary metrics. The resulting surface is
connected and orientable and its Euler characteristic is
$\sum_i(2-2h_i)-2D$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
  \begin{scope}
   \node[anchor=west,text=ink] at (-.35,1.50) {\textbf{(a)} Two different holes};
   \foreach \x in {0.65,5.0}{
     \fill[sea!6] (\x,0) circle (.84);
     \draw[sea,thick] (\x,0) circle (.84);
     \fill[ink] (\x,0) circle(1.2pt);
   }
   \draw[<->,ink] (.65,0)--node[fill=white,inner sep=1.5pt]{$\ge B$}(5,0);
   \draw[<->,rust,thick] (1.49,-.08)--node[below=2pt]{$>L/2$}(4.16,-.08);
   \draw[->,ink] (.65,0)--node[left]{$R$}(.65,.84);
  \end{scope}
  \begin{scope}[shift={(7.85,0)}]
   \node[anchor=west,text=ink] at (-.35,1.50) {\textbf{(b)} Return to the same hole};
   \fill[sea!6] (2.4,0) circle (.84);
   \draw[sea,thick] (2.4,0) circle (.84);
   \draw[ink,thick] (2.4,0) ++(55:.84) ..controls (5.4,1.36) and (5.4,-1.36).. ++(0,-1.376);
   \draw[rust,ultra thick] (2.4,0) ++(55:.84) arc(55:-55:.84);
   \foreach \a in {55,-55}{\fill[ink] (2.4,0) ++(\a:.84) circle(1.5pt);}
   \node[anchor=west] at (4.84,0) {$<L/2$};
   \draw[->,rust] (.74,.18)--(3.17,.04);
   \node[rust,anchor=east] at (1.30,.45) {shorter arc};
  \end{scope}
\end{tikzpicture}
\caption{The two possibilities for a short segment in a cut piece.
The separation of distinct holes rules out (a). In (b) the segment
can be replaced by the shorter boundary arc. The drawing is schematic.}
\label{fig:holes}
\end{figure}
We first work with the continuous metric obtained by gluing. Every
closed curve of length less than $L$ in a single piece is null-homotopic
in that piece. In fact it lifts to a closed curve in the hyperbolic
plane with the corresponding open disks removed, since it is contractible
in the original closed surface. Its convex hull has diameter less than
$L/2$, since the curve itself has this diameter bound by using the shorter
subarc, and passing to the convex hull does not increase diameter by
convexity of balls. Indeed, a ball of radius the original diameter
centered at any point of the curve contains the hull. The same is
then true of a ball of that radius centered at any point of the hull. Thus at most one lifted disk center is in this hull.
The curve has zero winding about any such center, since a full turn
outside the radius-$R$ disk costs at least $2\pi\sinh R=L$ by polar
coordinates. It contracts in a small open convex thickening of the hull
minus the lifted centers. Here one takes the thickening so small that
it still contains at most one center and uses that an open convex
disk minus a point has fundamental group detected by winding number.
Retract each punctured radius-$R$ disk radially onto its circle (the disks are locally finite) to obtain
a contraction in the complement of the open disks. Projecting back gives the desired contraction.

Now suppose a noncontractible loop of length less than $L$ exists.
Choose one piecewise smooth and transverse to all gluing circles with
as few intersections as possible. Approximation in the continuous metric
is permitted by the strict length bound. It must cross at least twice
since there are no loop edges. Some segment between consecutive crossings
has length less than $L/2$. As in Figure~\ref{fig:holes}, both endpoints must lie on the same boundary
of its piece since the distance between different holes is at least
$B-2R>L/2$. Close the segment by the shorter boundary arc. The closed
loop has length less than $L$, so by the preceding paragraph it contracts
in the piece. In particular the segment lifts with endpoints on the same
lifted circle. Radial projection from the exterior to that circle does
not increase length, whence the shorter boundary arc is no longer than
the segment. Replace the latter by the boundary arc and push slightly
into the adjacent piece. The resulting loop is homotopic to the original,
has length less than $L$ and has two fewer crossings, a contradiction.

Finally we pass to a smooth hyperbolic metric without shortening any
curve. A small collar of each gluing circle carries the metric
\[
 dt^2+f(t)^2\,du^2,\qquad
 f(t)=\frac{\sinh(R+|t|)}{\sinh R},\quad u\in\mathbb R/L\mathbb Z.
\]
Use a nonnegative even smooth mollifier $\eta$ of total mass one
supported in $(-\epsilon,\epsilon)$ for $\epsilon$ less than half the
collar width, and put
\[
 f_\epsilon(t)=\frac{(f*\eta)(t)}{\int\cosh(v)\eta(v)\,dv}.
\]
For $t\ge0$, replacing $|t-v|$ by $t-v$ in the integrand gives exactly
$f(t)$ after normalization. Thus $f_\epsilon\ge f$ by monotonicity and
symmetry, with equality for $|t|\ge\epsilon$. The distributional identity
$f''=f+2\coth(R)\delta_0$ gives $f_\epsilon''\ge f_\epsilon$.
The resulting smooth metric $b$ has curvature
$K_b=-f_\epsilon''/f_\epsilon\le-1$ on each collar and $-1$
elsewhere. It dominates
the glued metric. By uniformization \cite{Uni}, the conformal class of $b$ admits
a smooth hyperbolic metric $e^{2w}b$.
At a minimum of $w$, the curvature equation
$e^{2w}=-K_b+\Delta_b w$ implies $e^{2w}\ge1$ with the convention
$\Delta_b=\operatorname{div}\nabla$. The uniformized metric therefore
retains the required length bound.
\end{proof}

\subsection{Preserving a family of equal lengths}
\begin{lemma}\label{lem:exactglue}
Let $X$ be a closed orientable hyperbolic surface of genus $h$ and systole $L\ge2$, with a nonseparating
systole $\gamma$. Suppose that a closed orientable surface of genus $b\ge2$ admits a
hyperbolic metric of systole at least $L$. Then a closed hyperbolic
surface $Z$ of genus $h+b-1$ exists with
\[
 \operatorname{sys}(Z)=L,\qquad
 \operatorname{Kiss}(Z)\ge
 \operatorname{Kiss}(X)-O\big((1+L)e^{L/2}\big).
\]
The implied constant is absolute.
\end{lemma}

\begin{proof}
Choose a hyperbolic metric $Y$ of genus $b$ with systole exactly $L$.
To do so, move continuously from the supplied metric by shortening
one cuff of a pants decomposition to length less than $L$ in
Fenchel--Nielsen coordinates \cite[Chapters 3 and 6]{Buser}. The systole is continuous, for instance by
uniform comparison of nearby metrics on the compact surface.
Cut $X$ along $\gamma$ and $Y$ along any systole, then identify the two
boundary circles of the first cut surface with the two of the second by
orientation-reversing boundary isometries. The resulting metric is
hyperbolic because the circles are geodesic. The cut $X$ is connected,
so the result is connected even when the chosen systole in $Y$ separates.
The genus follows by adding Euler characteristics.

A closed geodesic disjoint from the seams has length at least $L$, and
each seam has length $L$. A closed geodesic transverse to the seams
has at least two segments in the cut surfaces, since each crossing
passes from one original surface to the other. Each segment has length
at least $L/2$. Indeed, in the corresponding uncut surface close it by
the shorter arc along the original systole. The resulting loop is
essential, since otherwise a lifted geodesic segment would join two
points on one geodesic line without lying on it. The closing arc costs
at most $L/2$. This proves the length claim and retains every systole
of $X$ disjoint from $\gamma$. Distinct retained geodesics stay
distinct, since the interiors of the cut surfaces embed by local
isometries and a free homotopy class has a unique geodesic representative.

It remains to bound the number lost. Partition $\gamma$ into at most
$1+L$ segments of length at most one. Lift one segment with endpoint
$o$ to the hyperbolic plane. Each systole crossing that segment has a
lift meeting the lifted segment and determines a deck
transformation $a$ translating along this lift by $L$ in either
chosen direction. At an intersection point $v$ of the lifted segment
and axis, the triangle inequality gives
\[
 L\le d(o,ao)\le d(o,v)+d(v,av)+d(av,ao)\le L+2.
\]
Distinct systoles give distinct transformations, since the axis
determines the projected curve. For $a\ne a'$ their image points
satisfy $d(ao,a'o)=d(o,a^{-1}a'o)\ge L$. If two have polar coordinates
$(r,0),(t,\theta)$ about $o$, the hyperbolic cosine law gives
\[
  2\sinh r\sinh t\sin^2(\theta/2)
     \ge\cosh L-\cosh 2 .
\]
For $L\ge3$ the angular separation is therefore at least a constant
times $e^{-L/2}$. For $2\le L\le3$ a fixed packing bound suffices.
There are $O(e^{L/2})$ such systoles per segment.
Summing and allowing for $\gamma$ itself proves the assertion.
\end{proof}

\section{Approximating a prescribed sum of genera}\label{sec:approx}

An arithmetic piece constructed with $A=Cq$, where $q$ is a prime
not dividing $CP$, contributes a multiple of $q^3-q$ to the genus
minus one. The next lemma approximates a prescribed sum on the scale
needed for Lemma~\ref{lem:disk}. It uses only the densities of two
sets inside progressions. The proof uses Weyl differencing
\cite{Vaughan}, the Fej\'er kernel and Fourier inversion \cite{SSFourier}.
We give the estimates because the progressions and sets vary with $g$.

\begin{lemma}\label{lem:approx}
Fix $0<\tau<1/20$ and $c_0>0$. Let $g$ be sufficiently large,
$Q$ a positive integer, $x>0$, $H=x/Q$, and
\[
 g^{2/3+4\tau}\le H^3\le g^{1.1},\qquad
 s=\lceil(\log g)^8\rceil .
\]
For $i=1,2$, let $\mathcal A_i$ consist of at least $c_0 H/\log g$
integers in one residue class modulo $Q$ lying in $I_i$, where
$I_1=[x,1.1x]$ and $I_2=[1.9x,2x]$. The two residue classes may differ.
Given $0.6\le b_i\le1.05$, set
$F(q)=b_i(q^3-q)/x^3$ on $\mathcal A_i$. For every $2.5\le\mu\le3.5$ there
are $q_1,\ldots,q_s\in \mathcal A_1\cup \mathcal A_2$, with repetition allowed, such that
\[
 \left|\sum_{j=1}^s F(q_j)-s\mu\right|<g^{-2/3-\tau}.
\]
\end{lemma}

\begin{proof}
\emph{The centered distribution.} Write $e(v)=\exp(2\pi\mathrm{i}v)$ and let $\|v\|$ denote distance
to the nearest integer. On the first set $F$ takes values between $0$
and $1.4$, and on the second between $4$ and $9$ for large $g$.
Mix the two uniform distributions with weights chosen to make
$\mathbb E F=\mu$. Both weights are bounded below by an absolute
positive constant. The centered variable $Y=F-\mu$ is bounded. Its variance $\sigma^2$
is bounded above and away from zero since the two ranges are
separated by at least $2.6$.
For $\phi(t)=\mathbb E e(tY)$, Taylor expansion uniformly gives
\[
 \phi(t)=1-2\pi^2\sigma^2 t^2+O(|t|^3),\qquad
 |\phi(t)|\le\exp(-c_1t^2)\quad (|t|\le t_0)
\]
for some fixed $c_1,t_0>0$.

\smallskip\noindent
\emph{A uniform bound away from zero frequency.}
We claim for a constant $c_2>0$ that
\begin{equation}\label{eq:fouriergap}
 |\phi(t)|\le 1-\frac{c_2}{(\log g)^4}
 \qquad(t_0\le |t|\le g^{2/3+2\tau}).
\end{equation}
Put $M=\lceil(\log g)^2\rceil$. For either full progression in $I_i$
we show that for each $v\in\mathbb R$ at most $o(H/\log g)$ of its
terms satisfy
\[
                 \|t F(q)-v\|\le 1/(4M),
\]
extending $F$ by the same polynomial to the rest of $I_i$.
For $t_0\le |t|\le g^\tau$, the derivative in absolute value is
comparable to $|t|/x$ and the phase ranges over an interval of length
$O(|t|)$. There are $O(1+|t|)$ inverse intervals, each containing
$O(1+H/(M|t|))$ progression points. The resulting bound
$O_{t_0}(|t|+H/M)$ suffices, since
$H\ge g^{2/9+4\tau/3}$ and $g^\tau=o(H/\log g)$.

For $g^\tau<|t|\le g^{2/3+2\tau}$, write the full progression as
$q=a+Qn$, $n\in J$, with $J$ an interval of at most $H$ consecutive
integers. For $1\le k<M$ the cubic $f(n)=ktF(a+Qn)$ has leading
coefficient $\alpha=ktb_i/H^3$. Put $d=1/(6|\alpha|)$, so
\[
              g^\tau\le\frac{g^{2\tau}}{6.3M}\le d\le
              \frac{H^3}{3.6g^\tau}\le H^3g^{-\tau}.
\]
For $S_k=\sum_{n\in J}e(f(n))$, two differencings give
\[
 |S_k|^4\ll H^3+
 H\sum_{1\le h,j\le H}\min\big\{H,\|hj/d\|^{-1}\big\},
\]
where a zero distance contributes $H$. In detail, write $J_h=J\cap(J-h)$ and $f_h(n)=f(n+h)-f(n)$.
Grouping by the difference $h$ and applying Cauchy--Schwarz gives
\[
 |S_k|^4=\left|\sum_{|h|\le H}\sum_{n\in J_h}e(f_h(n))\right|^2
 \le (2H+1)\sum_{|h|\le H}\left|\sum_{n\in J_h}e(f_h(n))\right|^2 .
\]
On expanding the squared first-difference sums, the terms with $h=0$ or second difference step $j=0$ contribute
$O(H^3)$ in total. Each remaining inner sum is a geometric progression
with linear coefficient $6\alpha hj$, proving the claim.

An integer $m=hj\le H^2$ has at most $g^{o(1)}$ representations
by the elementary divisor bound, since $H^2\le g^{11/15}$. To see this, for any fixed $\delta>0$
the factor $a+1$ associated to a prime power $p^a$ is at most
$p^{\delta a}$ for $p\ge 2^{1/\delta}$, and the finitely many smaller
primes cost a bounded factor depending only on $\delta$.
In each interval $[ud,(u+1)d)$ with integral $u$, the numbers
$m/d-u$ are spaced by at least $1/d$. Summing from both ends gives
\[
 \sum_{1\le m\le H^2}\min\{H,\|m/d\|^{-1}\}
 \ll (1+H^2/d)\big(H+d\log(2d)\big).
\]
Consequently
\[
 |S_k|^4/H^4\ll g^{o(1)}
      \big(H^{-1}+d/H^3+d^{-1}\big)\le g^{-\tau+o(1)} .
\]
Use the nonnegative Fej\'er kernel
$K_M(u)=M^{-1}|\sum_{j=0}^{M-1}e(ju)|^2$, which is at least
$4M/\pi^2$ when $\|u\|\le 1/(4M)$ by the sine formula. Its constant
coefficient is one and its other coefficients have modulus at most one.
Summing it at $tF(q)-v$ bounds the number in the specified arc by
\[
 O\big(H/M+\max_{1\le k<M}|S_k|\big)=o(H/\log g).
\]
This proves the assertion for both frequency ranges. In particular,
uniformly in the center of the arc, less than half of the probability
mass lies there, since $|\mathcal A_i|\ge c_0H/\log g$ for each $i$.
If the complex mean is nonzero, choose the center in its direction
after the centering shift by $t\mu$. Projecting onto this direction
(and treating zero mean trivially) gives
$|\phi(t)|\le(1+\cos(\pi/(2M)))/2$, establishing
\eqref{eq:fouriergap}.

\smallskip\noindent
\emph{Fourier inversion.} Let $Y_1,\ldots,Y_s$ be independent copies of $Y$,
$\epsilon=g^{-2/3-\tau}$, and take a nonzero nonnegative smooth
function $\psi$ compactly supported in $(-1,1)$. With
$\widehat\psi(t)=\int_{\mathbb R}\psi(u)e(-tu)\,du$, Fourier
inversion gives
\[
 \mathbb E\,\psi\!\left(\frac{Y_1+\cdots+Y_s}{\epsilon}\right)
 =\epsilon\int_{\mathbb R}\widehat\psi(\epsilon t)\phi(t)^s\,dt .
\]
The integral over $|t|\le t_0$, before multiplying by $\epsilon$, equals
\[
 \frac1{\sqrt{s}}\left(
 \frac{\widehat\psi(0)}{\sqrt{2\pi}\,\sigma}+o(1)\right).
\]
Indeed put $t=u/\sqrt{s}$. On bounded $u$-intervals the power is
$\exp(-2\pi^2\sigma^2u^2)+o(1)$ uniformly, and its absolute value
is dominated by $\exp(-c_1u^2)$ on the full rescaled interval.
The remaining integral up to $|t|=g^{2/3+2\tau}$ is
$O(g^{2/3+2\tau}\exp(-c_2(\log g)^4))$ by \eqref{eq:fouriergap}.
The tail beyond that point is $O_A(\epsilon^{-1}g^{-A\tau})$
for each fixed $A>0$ by rapid decay, since
$\epsilon g^{2/3+2\tau}=g^\tau$. Both errors are $o(s^{-1/2})$.
As $\widehat\psi(0)>0$ and $\sigma$ stays in a compact subinterval of $(0,\infty)$, the expectation is positive for all sufficiently large $g$ and the
support of $\psi$ proves the result.
\end{proof}

\clearpage
\section{Realizing every sufficiently large genus}\label{sec:all}
We now choose the arithmetic pieces. One piece contains
all the systoles we intend to keep. The other pieces supply the
remaining genus to within the range of the disk surgery.

\begin{proof}[Proof of Theorem~\ref{th:every}]
Choose a fixed $\delta$ with $3c/\log 2<\delta<1/45$.
Fix $0<\tau<1/20$ small enough that $2/3+4\tau<1-15\delta$.
Use the notation of Section~\ref{sec:level}, with
\[
 r=\lfloor\delta G(g)\rfloor,\qquad s=\lceil(\log g)^8\rceil .
\]
By the prime number theorem for $1\bmod 4$ \cite{Dav} we have $P=g^{\delta+o(1)}$
and $p=O(\log g)$. Put
\[
 M=\frac{P^3V(P)}{2^{r+1}}.
\]
For $A$ satisfying \eqref{eq:base} and \eqref{eq:crt},
Proposition~\ref{prop:count} gives the genus $h(A)$ and systole $L(A)$
\begin{equation}\label{eq:block}
 h(A)-1=M A^3 V(A),\qquad
 L(A)=2\arcosh(1+(AP/p)^2/2).
\end{equation}
Under \eqref{eq:base} alone we have the same genus, and the right
side of the length formula is a lower bound by Lemma~\ref{lem:trace}.
Define
\[
 C_0=10^5 P^2,\qquad
 x=\left(\frac{g}{3s M C_0^3}\right)^{1/3},\qquad Q=P^2 .
\]
Since $s$ and $2^r$ are $g^{o(1)}$, we have
$M=g^{3\delta+o(1)}$, $x=g^{1/3-3\delta+o(1)}$ and
$x/C_0=g^{1/3-5\delta+o(1)}\to\infty$. In particular
\[
 (x/Q)^3=g^{1-15\delta+o(1)}\ge g^{2/3+4\tau},
\]
and the upper bound $(x/Q)^3\le g^{1.1}$ is automatic. This explains
the restriction $\delta<1/45$ needed for Lemma~\ref{lem:approx}.

\paragraph{The surface carrying the equal lengths.}
For $a=1,2$ choose $A_a$ in the class satisfying \eqref{eq:base} and \eqref{eq:crt}
within $462P^2$ of $C_0x/2$. Set $N_a=PA_a$. For either choice
\[
 h(A_a)-1=(1+o(1))V(A_a)\frac{g}{24s}\asymp g/s
\]
since $1/\zeta(2)\le V(A_a)\le1$ and $A_a\sim C_0x/2$.
By Lemma~\ref{lem:paired} one of these choices gives a
surface $X$ of genus $h=h(A_a)$ with $N=N_a$ and
\[
 \Kiss(X)\gg\frac{(h-1)N}{p^2(\log N)^5},\qquad
 L=\sys(X)=4\log(N/p)+O(1).
\]
From $N^3\asymp 2^r g/s$ we obtain
\begin{align}
 L&=\tfrac43\log g+\tfrac43 r\log2+O(\log\log g),\label{eq:preslength}\\
 \log\big(\Kiss(X)/g^{4/3}\big)&\ge
           \tfrac13 r\log2-O(\log\log g).\label{eq:preskiss}
\end{align}
For example, the loss from the count in \eqref{eq:preskiss} is bounded
by $\tfrac43\log s+2\log p+5\log\log N+O(1)=O(\log\log g)$.

There is a nonseparating systole on $X$. Indeed, two systoles on a
closed hyperbolic surface meet at most once, since otherwise two shorter
subarcs between the same two points give an essential loop of length
at most $L$ with corners that can be shortened. Essentiality follows
from uniqueness of the geodesic segment between two lifts.
A separating curve has zero intersection number modulo two with every
closed curve. Thus if all systoles separated, they would be pairwise disjoint
and number at most $3h-3$ by the pants decomposition bound \cite{Buser}, contrary to \eqref{eq:preskiss}.

\paragraph{Two families of auxiliary surfaces.}
In each $I_i$ of Lemma~\ref{lem:approx}, the prime number theorem
gives $\gg x/\log g$ primes \cite{Dav}. By pigeonholing modulo $Q$, choose a
residue $a_i$ containing a set $\mathcal A_i$ of at least
$c_0H/\log g$ such primes for an absolute $c_0>0$, where $H=x/Q$.
The residues are units since these primes exceed $p$.
Choose $C_i$ in $[C_0,C_0+42P^2]$ such that
\[
  C_i\equiv1\bmod42,\qquad (C_i a_i P_j)^2\equiv-4\bmod p_j^2
               \quad(1\le j\le r).
\]
This is possible by the Chinese remainder theorem. For $q\in\mathcal
A_i$ put $A=C_iq$. The trace bound of Lemma~\ref{lem:trace} holds,
since only the congruences at $p_j^2$ and coprimality with $P$ enter
its proof. Neither of the extra conditions on $AP_r$ at $21$ and
$11$ is needed for this lower bound. All primes dividing $AP$ split
in $B$. Hence the genus formula in \eqref{eq:block} holds by the
index computation, and the systole is at least $L$ since $C_iq>A_a$.

As $q\ge x>C_i$ for large $g$, the genus excess of each auxiliary surface is exactly
\[
 h(C_iq)-1=M C_i^3 V(C_i)(q^3-q)
       =\frac{g}{3s}F(q),\qquad b_i=(C_i/C_0)^3 V(C_i).
\]
In particular $0.6\le1/\zeta(2)\le b_i\le(1+42/10^5)^3<1.05$,
and each excess is comparable to $g/s$.

\paragraph{Matching the integer genus.}
Put $T=g^{1/3-\tau/2}$ and $\mu=3(g-h-T)/g=3+o(1)$.
Apply Lemma~\ref{lem:approx} and let $h_1,\ldots,h_s$ be the genera
of the corresponding auxiliary surfaces. Then the integer
\[
 D=g-h-\sum_{j=1}^s(h_j-1)
\]
satisfies $|D-T|<g^{1/3-\tau}/(3s)$. Thus $D\sim T$ and $D\ge s-1$.
On the other hand \eqref{eq:preslength} gives
\[
  \min_j(h_j-1)e^{-L/2}/L^2=g^{1/3+o(1)}.
\]
The ratio of $D$ to this quantity is
$g^{-\tau/2+o(1)}\to0$. By Lemma~\ref{lem:disk} we get a surface
of systole at least $L$ and genus
$b=1+\sum_j(h_j-1)+D=1+g-h$.

Use Lemma~\ref{lem:exactglue} to attach this surface, after a possible
deformation, to $X$. The genus is exactly $g$ and the systole is $L$.
The loss in the count of shortest geodesics is at most
$O((1+L)e^{L/2})=g^{2/3+o(1)}$, hence negligible relative to
\eqref{eq:preskiss}. Since $r=\delta G(g)+O(1)$ and
$\delta\log 2/3>c$, equations \eqref{eq:preslength} and
\eqref{eq:preskiss} prove both assertions.
\end{proof}

\appendix
\section{Normal congruence covers of the fixed lattice}\label{sec:upper}

For comparison we give bounds on the possible secondary terms for
a larger class of arithmetic surfaces. Keep the lattice $\Gamma$ of
Section~\ref{sec:level}. A congruence subgroup contains the image of
a kernel of reduction modulo some integer $N$. Its \emph{level} is
the least such positive integer.

\begin{theorem}\label{th:upper}
Let $H$ be a torsion-free normal congruence subgroup of $\Gamma$
of level $N$ coprime to $42$, of index $m$, and let
$X=H\backslash\HH^2$ have genus $g$. Then
\[
             \Kiss(X)\ll mN,\qquad \sys(X)\le 4\log N+O(1).
\]
In particular, as $g\to\infty$ in this class,
\begin{align*}
 \log(\Kiss(X)/g^{4/3})&\le
 \left(\frac{\log 2}{9}+o(1)\right)\frac{\log g}{\log\log g},\\
 \sys(X)-\tfrac43\log g&\le
 \left(\frac{4\log 2}{9}+o(1)\right)\frac{\log g}{\log\log g}.
\end{align*}
\end{theorem}

\begin{proof}
For $N=1$ we have only the fixed base group, so we can assume
$N>1$ throughout.
\smallskip

\noindent\emph{Scalar reduction.}
Write $J$ for the reduction of the full inverse image of $H$ in $\OO^1$.
By strong approximation \cite[Theorem 28.2.11(c)]{Voight}, $J$ is normal in
$\prod_{q^e\parallel N}\SL_2(\Z/q^e\Z)$. We show that $J$ is scalar
in every component. In fact, minimality of $N$ forbids $J$ from containing
the full kernel of reduction from $q^e$ to $q^{e-1}$ supported in that
component. Otherwise the full inverse image would already contain
the kernel of reduction modulo $N/q$.

When $e=1$, a nonscalar projection would give a noncentral
commutator supported there, by commuting with elements of this factor.
Indeed the center of $\PSL_2(\FF_q)$ is trivial, since its faithful
doubly transitive action on the projective line has point stabilizers
fixing just one point. Write $F=\SL_2(\FF_q)$ and $U=J\cap F$ for
the subgroup supported in this factor. The projective action of $U$
is then nontrivial and normal, hence transitive since its orbits
form an invariant partition. Thus $F=U B_0$ with $B_0$ the solvable
upper triangular stabilizer of infinity. The quotient $F/U$ is
solvable. It is also perfect since for $q\ge5$ every elementary
unipotent is a commutator with $\operatorname{diag}(t,t^{-1})$ for
a choice with $t^2\ne1$, and these unipotents generate $F$. Hence
$U=F$, a contradiction.

For $e\ge2$ the last kernel is the additive group
$1+q^{e-1}\mathfrak{sl}_2(\FF_q)$. The adjoint action on the traceless
matrices is irreducible. Indeed, conjugation by an upper or lower
unipotent with parameter $t$ is quadratic in $t$, so taking the difference
at $1$ and $-1$ shows that a stable subspace is a Lie ideal. The Lie
algebra is simple for $q\ge5$. Indeed the adjoint action of
$\operatorname{diag}(1,-1)$ has three distinct eigenvalues $0,2,-2$,
so a nonzero ideal contains one of the three standard basis lines.
Bracketing then gives the other two. If an element has nonscalar reduction
modulo $q$, it cannot centralize both
off-diagonal matrix units. Commuting with the last kernel then gives a nonzero element of
that kernel in $J$, which is impossible by irreducibility. Otherwise a
nonscalar component is $\pm(1+q^a W)$ with $1\le a<e$ and
$W$ traceless and nonzero modulo $q$. Commuting with a suitable element
of this factor gives $1+q^a W'$ supported there with $W'\ne0\bmod q$.
Raising to the power $q^{e-1-a}$ gives the same contradiction by binomial
expansion.

Thus $J$ is a subgroup of the scalar signs containing the global sign.
The rest of the argument applies to any such choice, even at a level
not assumed minimal. In particular
\begin{equation}\label{eq:indexupper}
 m=\frac{N^3}{|J|}\prod_{q\mid N}(1-q^{-2}),\qquad
              |J|\le 2^{\omega(N)},
\end{equation}
where $\omega$ counts distinct prime divisors.

\smallskip\noindent
\emph{An upper bound for the trace.}
Write $T,\Delta,\ell$ as in Section~\ref{sec:count}. In particular
$N^2\mid T^2-4$, so $T>N$.
Choose $1\le k\le21$ with $kN^2\equiv1\bmod21$. The polynomial
$Y^2-kNY-k$ has discriminant $k(kN^2+4)$, a nonsquare unit at
both $3$ and $7$, since multiplication by $N^2$ gives $5$ modulo
$21$. Its quadratic order embeds in $\OO$ by the same local argument as in Lemma~\ref{lem:embed}.
For a root $u$ in $\OO$, the element $1+Nu$ has norm one, trace
$2+kN^2$ and trivial reduction. Thus
\[
 N<T\le 2+21N^2,\qquad
 \ell=2\arcosh(T/2)\asymp\log N,\qquad
 \Delta=(T^2-4)/N^2\ll N^2.
\]
In particular $\ell\le4\log N+O(1)$, and
Corollary~\ref{cor:estimate} gives $\Kiss(X)\ll mN$.

Finally, $\omega(N)\le(1+o(1))\log N/\log\log N$ follows from
$\omega(N)!\le N$. By \eqref{eq:indexupper} and $g=m+1$ we have
$\log g\sim3\log N$ and
\[
 \log N-\tfrac13\log g
     \le \tfrac13\omega(N)\log 2+O(1).
\]
Since $\log N/\log\log N\sim G(g)/3$, the right side is at most
$((\log 2)/9+o(1))G(g)$. Apply the count bound to
$\log(\Kiss(X)/g^{4/3})$ and multiply the last display by four for
the length bound.
\end{proof}

\section*{Use of artificial intelligence}
The research question was selected by the author. OpenAI's ChatGPT and
Codex were used extensively to develop the construction and proofs, search
the literature, check arguments, and prepare and revise the text and figure.
The mathematical arguments are given in the paper. The AI-assisted checks
do not constitute independent human review or formal verification.

\end{document}